\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,tikz,needspace}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\HH}{\mathsf H}
\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathcal C}
\newcommand{\DD}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\A}{\mathcal A}
\newcommand{\N}{[p]}
\newcommand{\mi}[1]{\overline{#1}}
\newcommand{\hm}{\operatorname{hom}}
\newcommand{\clcone}{\overline{\operatorname{cone}}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\cnt}{\mathrm{num}}
\newcommand{\den}{\mathrm{den}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\hypersetup{pdftitle={Entropy Cones as Exposed Faces of Graph Homomorphism Profiles},
  pdfauthor={Ben Lund, Chuandong Xu}}
\author{Ben Lund\thanks{Institute of Mathematics and Interdisciplinary Sciences,
  Xidian University, Xi'an, 710071, China. Email:
  \href{mailto:lund.ben@gmail.com}{\texttt{lund.ben@gmail.com}}.}
  \and Chuandong Xu\thanks{School of Mathematics and Statistics,
  Xidian University, Xi'an, 710071, China. Supported by the National Natural
  Science Foundation of China (No.~12571378). Email:
  \href{mailto:xuchuandong@xidian.edu.cn}{\texttt{xuchuandong@xidian.edu.cn}}.}}
\numberwithin{equation}{section}
\title{Entropy Cones as Exposed Faces of\\Graph Homomorphism Profiles}
\date{14 December 2026}

\begin{document}
\maketitle

\begin{abstract}
For every $p$ we realize the $p$-variable almost-entropic cone as an exposed face of each of two cones associated with the same finite family of graphs: the cone of logarithmic homomorphism counts and the cone of negative logarithmic homomorphism densities. Both isomorphisms are rational and linear, and the graphs may have arbitrarily high vertex connectivity. For $p=4$, a theorem of Takahashi implies that neither graph cone is semialgebraic.
Agreement probabilities of random homomorphisms yield simultaneous bounds on all marginal entropies after conditioning on a common event. Applying these bounds away from the faces, we transform any rational homogeneous linear information inequality into an equivalent comparison of two homomorphism densities. The two graphs have the same number of edges and any prescribed positive vertex connectivity.
\end{abstract}

\section{Introduction}

The entropy of a random homomorphism and its restrictions can be used to bound graph homomorphism counts. We prove a converse of a geometric nature. A single supporting equality on a suitable family of logarithmic counts recovers the entire cone of marginal entropies up to closure. The same family works for densities, although normalization introduces an extra degree of freedom.

All graphs are finite, simple and undirected. Write $v(F)$ and $e(F)$ for the order and size of $F$, and $\hm(F,G)$ for the number of homomorphisms from $F$ to $G$. For $v(G)>0$ put $t(F,G)=\hm(F,G)/v(G)^{v(F)}$. For a finite list $\F$ consider the closed convex cones
\begin{align*}
 \CC_{\den}(\F)&=\clcone\{(-\log t(F,G))_{F\in\F}:G\},\\
 \CC_{\cnt}(\F)&=\clcone\{(\log\hm(F,G))_{F\in\F}:G\},
\end{align*}
where $G$ ranges over graphs of positive order admitting a homomorphism from every $F\in\F$. All logarithms are natural. Categorical products of hosts multiply both profiles coordinatewise. Thus the tropicalizations of the density and number profiles are $-\CC_{\den}(\F)$ and $\CC_{\cnt}(\F)$, respectively, by \cite[Lemma~2.2(2)]{BRST}.

For an integer $p\ge1$ let $\A$ be the collection of $m=2^p-1$ nonempty subsets of $\N=\{1,\ldots,p\}$. For a finite joint law of $X=(X_1,\ldots,X_p)$, write $X_A=(X_i)_{i\in A}$ and let $\HH$ denote Shannon entropy, $\HH(X)=-\sum_x\PP(X=x)\log\PP(X=x)$, with $0\log0=0$. The \emph{almost-entropic cone} is
\[
 \Gamma_p=\clcone\{(\HH(X_A))_{A\in\A}: X\text{ has a finite joint law}\}.
\]
By a theorem of Zhang and Yeung (see \cite[\S1]{MC}), the closure of the set of entropy vectors is a convex cone and hence equals $\Gamma_p$. We put $h_\varnothing=0$ and abbreviate $h_{\{i\}}$ to $h_i$, and similarly for larger sets.

\begin{theorem}\label{thm:faces}
For any integers $p,k\ge1$ there is a list $\F$ of at most $2^p+2$ finite simple graphs, each of vertex connectivity at least $k$, such that both $\CC_{\cnt}(\F)$ and $\CC_{\den}(\F)$ have exposed faces rationally linearly isomorphic to $\Gamma_p$. In the density cone this face lies in a larger exposed face isomorphic to $\Gamma_p\times\RR_{\ge0}$, as its zero slice in the last coordinate.
\end{theorem}

In each cone, the entropy vector determines every coordinate on the corresponding face and can be recovered from those coordinates. Both directions use rational linear maps. For counts the order of the host is not among the required measurements.

Blekherman, Raymond, Singh and Thomas \cite[Question~1.1]{BRST} asked whether the density cone is always polyhedral for connected graphs. Blekherman and Raymond \cite[Conjecture~2.14]{BR} conjectured rational polyhedrality for the number cone of any finite family of connected graphs.\footnote{For a Lean refutation of the latter conjecture, see \href{https://github.com/lefttosolve2/open-math-agents/pull/165139}{\texttt{@MattGaiser} with GPT-6.1-sol, Left to Solve (2026)}.} The following consequence gives a common obstruction to both properties.

\begin{corollary}\label{cor:geometry}
For every $k\ge1$ there is a finite family of graphs of vertex connectivity at least $k$ for which both logarithmic cones are nonpolyhedral. In fact neither cone is semialgebraic. Neither admits a finite-dimensional semidefinite lift.
\end{corollary}

Nonpolyhedrality follows from Mat\'u\v{s}'s theorem on $\Gamma_4$ \cite{Matus}. The stronger conclusion uses Takahashi's result \cite{Takahashi} that $\Gamma_4$ is not semialgebraic, i.e., it admits no description by a finite Boolean combination of real polynomial sign conditions. Section~\ref{sec:geometry} also treats the dual cones of valid exponents.

An isomorphism on a face translates an information inequality into a graph inequality subject to an equality constraint. Our second result removes the constraint. It uses bounds, valid throughout the cone, on the discrepancy from a single almost-entropic vector.

A graphon is a symmetric measurable function $W:[0,1]^2\to[0,1]$; $t(F,W)$ is the integral of $\prod_{uv\in E(F)}W(x_u,x_v)$ over one independent uniform coordinate per vertex. A core is a graph all of whose endomorphisms are automorphisms. A graph retracts to a subgraph if it maps homomorphically onto it while fixing it pointwise.

\begin{theorem}\label{thm:pair}
Given $p,k\ge1$ and rational coefficients $c_A$, one can effectively construct simple graphs $F_+,F_-$ with $e(F_+)=e(F_-)>0$ and vertex connectivity exactly $k$ such that
\begin{gather*}
 \sum_{A\in\A} c_A\HH(X_A)\ge0\quad\text{for every finite joint law}\\
 \Longleftrightarrow\qquad
 t(F_+,W)\ge t(F_-,W)\quad\text{for every graphon }W.
\end{gather*}
It is equivalent to test all finite simple hosts. For fixed $p,k$ both outputs retract to the same fixed core. Each has $k$ specified vertices whose removal leaves components of order bounded in terms of $p,k$ alone.
\end{theorem}

\begin{corollary}\label{cor:finite}
Fix $p=4$ and $k\ge1$. For every $N$ some output pair passes the comparison on every host of order at most $N$, and on all their finite tensor products, but fails on another finite host.
\end{corollary}

The two graphs in Theorem~\ref{thm:pair} need not have the same order. The pair in Corollary~\ref{cor:finite} depends on $N$. The assertion excludes a uniform test size, not a decision procedure.

\subsection{Related work}

Entropy has been used to compare homomorphism counts \cite{KR} and to study graph limits via prescribed marginals \cite{Szegedy}. For conjunctive queries with an acyclic containing query, Abo Khamis et al.\ \cite{AK} relate bag-set containment to max-information inequalities.

The preprint contributed by Noel \cite[Theorems~1 and~3]{Noel} uses rigid templates and moment estimates to map an exposed face of a density cone linearly onto the tight almost-entropic cone, yielding nonpolyhedrality. In Theorem~\ref{thm:faces}, the entire face is isomorphic to $\Gamma_p$, including its modular part, for both counts and densities on the same family.

Chen \cite[\S\S7--8]{Chen} obtains a nonsemialgebraic density cone on four graphs and also reduces linear information inequalities to density comparisons between two connected graphs. Theorem~\ref{thm:pair} prescribes the exact vertex connectivity and, for fixed $p,k$, a common core independent of the coefficients.

\subsection{Proof outline}

Gluing two copies of a graph on specified vertices counts pairs of homomorphisms that agree there. For a uniform marginal the negative logarithm of this agreement probability is its entropy. In general the two quantities differ. Two further graphs measure moments of a product in which \emph{all} marginal tests share one random homomorphism. This yields a single conditioning event for all marginals and hence simultaneous entropy bounds (Sections~\ref{sec:graphs} and~\ref{sec:event}).

For the reverse inclusion we realize uniform distributions on tables of words of a prescribed joint type. Realizing the counts requires one homomorphism per row. For densities we encode the entropy private to each variable in the singleton coordinates. A second supporting equality eliminates the extra degree of freedom introduced by normalization (Sections~\ref{sec:raw} and~\ref{sec:density}). Finally, the simultaneous bounds yield a product inequality. In Section~\ref{sec:pair} we identify a common set of vertices across its factors and condition on their images to obtain the comparison of two connected graphs.

\section{Graph constructions and collision probabilities}\label{sec:graphs}

Fix $p,k\ge1$. Choose a $k$-connected graph $H$ whose only endomorphism is the identity. Require that $H$ contain disjoint sets $R_1,\ldots,R_p$ of $k$ vertices with independent union, and a vertex $z$ outside the union adjacent to a distinguished vertex $r_i$ of each $R_i$. Such a graph can be found effectively (Appendix~\ref{sec:appendix}). The endomorphism condition will force homomorphisms into the hosts constructed below to respect a prescribed partition.

For $A\in\A$ put $R_A=\bigcup_{i\in A} R_i$. Form $D_A$ from two copies of $H$ by identifying corresponding vertices of $R_A$. For $j=1,2$, form $T_j$ from a central copy of $H$ by attaching, for each $A\in\A$, $j$ further copies along $R_A$. Make no other identifications. Our list is
\[
             \F=(H,(D_A)_{A\in\A},T_1,T_2).
\]
All copies are edge-disjoint by independence of the roots. Since every attachment uses at least $k$ vertices, deleting fewer than $k$ vertices leaves each copy connected and meeting the central one. Hence all $2^p+2$ graphs are $k$-connected. Isomorphic entries can be suppressed, since the corresponding coordinates are recovered by duplication.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[box/.style={draw=black,fill=white,minimum width=13mm,minimum height=8mm},every node/.style={font=\small},line width=.5pt]
\node[box] (a) at (0,0) {$H$};
\node[box] (b) at (0,1.9) {$H$};
\draw (a)--node[right]{$R_1$}(b);
\node at (0,-.83) {$D_{\{1\}}$};
\foreach \x/\j in {4/1,9/2}{
 \node[box,fill=black!15] (h\j) at (\x,0) {$H$};
 \foreach \i/\tag in {-1/1,0/{12},1/2}{
  \ifnum\j=1
    \node[box,minimum width=10mm] (t) at (\x+\i*1.55,1.9) {$H$};
    \draw (h\j)--node[pos=.48,fill=white,inner sep=1pt]{$R_{\tag}$}(t);
  \else
    \coordinate (s) at (\x+\i*1.8,1.15);
    \draw (h\j)--node[pos=.66,fill=white,inner sep=1pt]{$R_{\tag}$}(s);
    \foreach \d in {-.4,.4}{
     \node[box,minimum width=7mm] (tt) at (\x+\i*1.8+\d,1.9) {$H$};
     \draw (s)--(tt);
    }
  \fi
 }
 \node at (\x,-.83) {$T_{\j}$};
}
\end{tikzpicture}
\caption{Identifications for $p=2$. A line labelled $R_A$ identifies the indicated roots with those of the central copy; the branches in $T_2$ indicate two attachments along the same set. Here $R_{12}=R_1\cup R_2$.}\label{fig:copies}
\end{figure}

Fix a host $G$ with $M=\hm(H,G)>0$. Sample a uniform homomorphism $H\to G$; let $X_i$ be the ordered tuple of images of $R_i$. Write
\[
 P_A(u)=\PP(X_A=u),\qquad s_A=\sum_u P_A(u)^2,\qquad a_A=-\log s_A .
\]
The quantity $s_A$ is the probability that two independent maps sampled in this way agree on $R_A$. In particular,
\begin{equation}\label{eq:D}
 \hm(D_A,G)=M^2s_A.
\end{equation}
For a given central map the number of extensions to a copy attached along $R_A$ is $M P_A(X_A)$. Normalize this count by its mean $M s_A$ and put
\[
 Z_A=\frac{P_A(X_A)}{s_A},\qquad Z=\prod_{A\in\A}Z_A,\qquad
 B_j=\EE Z^j\quad(j=1,2).
\]
Each $Z_A$ has mean one. Conditional on the central map, all attachments can be chosen independently, whence
\begin{equation}\label{eq:T}
 \hm(T_j,G)=M\,\EE\prod_{A\in\A}(M P_A(X_A))^j
       =M^{1+jm}\left(\prod_{A\in\A}s_A\right)^j B_j .
\end{equation}
In particular, $M>0$ suffices for positivity of all the counts. If each marginal is uniform on its support, then $a_A=\HH(X_A)$ and $B_1=B_2=1$. The two moments allow us to compare the collision entropies $a_A$ with the Shannon entropies of a single suitably conditioned law.

\section{Simultaneous entropy bounds}\label{sec:event}

Let $X$ now have an arbitrary finite joint law and retain the notation of Section~\ref{sec:graphs}. A separate truncation of each marginal need not leave a common set of outcomes. We instead bound the product $Z$ from below and its individual factors from above on the same event. The two costs of this restriction are measured by
\begin{equation}\label{eq:penalty}
 \Delta=\log(B_2/B_1^2),\qquad
 U=(m-1)\Delta-\log B_1,\qquad V=2\Delta .
\end{equation}
Both $U$ and $V$ are nonnegative. Indeed, $\Delta\ge0$ by Cauchy--Schwarz, while H\"older's inequality gives $\EE Z^{1/m}\le1$ and
\[
 B_1\le(\EE Z^{1/m})^{m/(2m-1)} B_2^{(m-1)/(2m-1)} .
\]
Thus $U=(m-1)\log B_2-(2m-1)\log B_1\ge0$, also for $m=1$ since then $B_1=1$. By \eqref{eq:D} and \eqref{eq:T}, $U,V$ are rational linear forms in the log counts.

\begin{lemma}\label{lem:event}
There is an event $E$ determined by $X$, of probability $\pi\ge e^{-\Delta}/8$, with the following property. Writing $\HH'$ for Shannon entropy under the law conditioned on $E$, we have simultaneously for all $A\in\A$
\begin{equation}\label{eq:event}
 a_A-V-2\log8\ \le\ \HH'(X_A)
       \le\ a_A+U+\log2+(m-1)\log(8m).
\end{equation}
\end{lemma}
\begin{proof}
Take $E=\{Z\ge B_1/2,\ \max_{A\in\A}Z_A\le8m e^\Delta\}$. By Cauchy--Schwarz,
\[
 B_1/2\le\EE[Z\,\mathbf 1_{\{Z\ge B_1/2\}}]
          \le (B_2\,\PP(Z\ge B_1/2))^{1/2}.
\]
The first condition therefore holds with probability at least $e^{-\Delta}/4$. The second fails with probability at most $e^{-\Delta}/8$ by Markov's inequality and the union bound. On $E$ every factor satisfies
\[
              Z_A\ge\frac{B_1}{2(8m e^\Delta)^{m-1}}=:\eta .
\]
Each surviving value of $X_A$ has original probability at least $\eta s_A$, so $\HH'(X_A)\le\log(1/(\eta s_A))$. Conversely, the conditional probabilities satisfy $P'_A(u)\le P_A(u)/\pi$, and Jensen's inequality gives
\[
 \HH'(X_A)=\EE'[-\log P'_A(X_A)]
 \ge-\log\sum_u P'_A(u)^2
 \ge a_A+2\log\pi .
\]
Substitution of the bounds on $\eta$ and $\pi$ proves \eqref{eq:event}.
\end{proof}

Take $r$ independent copies of the joint tuple $X$ and group their $i$th coordinates into one variable for each $i$. The quantities $a_A,\log B_j,U,V$ scale by $r$. Apply Lemma~\ref{lem:event} to the product law and divide the resulting entropy vector by $r$. These vectors lie in $\Gamma_p$ and are bounded by \eqref{eq:event}; any limit point $h$ satisfies
\begin{equation}\label{eq:box}
      a_A-V\le h_A\le a_A+U\qquad(A\in\A).
\end{equation}
Moreover, if the alphabet of $X_i$ has size $n_i$, then $h_i\le\log n_i$, since conditioning leaves at most $n_i^r$ values of the grouped variable.

\section{The exposed face for homomorphism counts}\label{sec:raw}

Counts and densities multiply under tensor products of hosts. Thus every point of either graph cone is a limit of individual logarithmic profiles divided by scales $L\to\infty$: to approximate a conic combination, take the tensor product with multiplicities $\lfloor L\lambda_i\rfloor$ for its coefficients $\lambda_i$, then pass to a diagonal sequence. The origin is obtained by scaling a fixed profile.

Put $w=\log M$. Equations \eqref{eq:D} and \eqref{eq:T} give
\begin{align}
 \log\hm(D_A,G)&=2w-a_A,\notag\\
 \log\hm(T_j,G)&=(1+jm)w-j\sum_A a_A+\log B_j .\label{eq:rawcoords}
\end{align}
Together with $w$, these equations give an invertible rational linear change of coordinates. We use the same symbols for the corresponding linear forms on the cone.

The full root tuple takes at most $M$ values, so $s_{\N}\ge 1/M$ and $w\ge a_{\N}$. Consider the exposed face of $\CC_{\cnt}(\F)$ defined by
\begin{equation}\label{eq:rawface}
                 U+V+w-a_{\N}=0 .
\end{equation}
The three nonnegative terms $U,V,w-a_{\N}$ vanish separately, giving $\log B_1=\log B_2=0$ and $w=a_{\N}$. Along a sequence of scaled profiles converging to a point of the face, \eqref{eq:box} places the scaled collision entropies within a vanishing distance of $\Gamma_p$. Thus $a=h\in\Gamma_p$ on the face, and its coordinates in the order $H,(D_A)_A,T_1,T_2$ are
\begin{equation}\label{eq:rawinverse}
 \left(h_{\N},\ (2h_{\N}-h_A)_A,\
       \left((1+jm)h_{\N}-j\sum_A h_A\right)_{j=1,2}\right).
\end{equation}

For the converse we need the equality $w=a_{\N}$ as well as uniformity of all projections. We realize the former by making each row of a table determine a unique homomorphism.

\subsection{Realization by tables}\label{sec:table}

A \emph{quasi-uniform table} is a finite nonempty set of distinct rows with $p$ entries such that a uniformly chosen row projects uniformly onto the set $S_A$ of distinct projected rows for each $A\in\A$.

\begin{lemma}\label{lem:type}
For every $h\in\Gamma_p$ there is a sequence of quasi-uniform tables with scales $L\to\infty$ such that $\log |S_A|/L\to h_A$ for every $A$.
\end{lemma}
\begin{proof}
For a rational joint law $P$, choose $l$ divisible by its denominators. Take as rows all words in which each joint outcome $u$ occurs exactly $lP(u)$ times. The entry in column $i$ is the corresponding word of $i$th coordinates. Permutations of positions act transitively on words with the prescribed marginal frequencies $P_A$ and commute with projection, so every such word has the same number of lifts. By Stirling's formula,
\[
 \log |S_A|=\log\frac{l!}{\prod_u(lP_A(u))!}
            =l\,\HH(X_A)+O_P(\log(l+1)).
\]
Entropy is continuous on a fixed finite alphabet. Cartesian products of tables preserve quasi-uniformity and add the log support sizes. Hence finite conic combinations are approximated by taking products with lengths rounded to admissible multiples of the respective denominators, in proportion to the coefficients. A diagonal sequence gives the claim for the closure.
\end{proof}

Given such a table, replace each vertex $u$ of $H$ by an independent set $C_u$. Use one vertex per row in $C_z$, one per letter occurring in column $i$ in $C_{r_i}$, and a singleton elsewhere. Join classes completely along edges of $H$ and put no other edges, with the sole modification that
\[
  \text{row }w\in C_z\ \sim\ \text{letter }a\in C_{r_i}
           \quad\Longleftrightarrow\quad w_i=a .
\]
Composing any homomorphism from $H$ to this host with the projection onto classes gives the identity endomorphism of $H$. Consequently every $u$ maps into $C_u$, and the choice of a row in $C_z$ determines the map uniquely. Every row occurs. Quasi-uniformity now gives
\[
        M=|S_{\N}|,\qquad s_A=1/|S_A|,\qquad B_1=B_2=1.
\]
These profiles satisfy \eqref{eq:rawface} exactly. By Lemma~\ref{lem:type} their rescalings realize every vector in \eqref{eq:rawinverse} in the limit. The inverse is $h_A=2w-\log\hm(D_A,G)$ in linear coordinates. This proves the assertion of Theorem~\ref{thm:faces} for counts.

\section{The exposed faces for homomorphism densities}\label{sec:density}

Let $n=v(G)>0$, $\tau=t(H,G)>0$ and $d=-\log\tau$. The identification in $D_A$ reduces the number of vertices by $k|A|$, so \eqref{eq:D} gives
\begin{equation}\label{eq:q}
 Q_A=\frac{t(D_A,G)}{\tau^2}=n^{k|A|}s_A,\qquad
 q_A=\log Q_A=k|A|\log n-a_A .
\end{equation}
Here $Q_A\ge1$ compares the actual collision probability with the uniform baseline $n^{-k|A|}$. Set $q_\varnothing=0$. The corresponding reduction in $T_j$ is $jk\sum_{A\in\A}|A|$, so
\begin{equation}\label{eq:denscoords}
 t(T_j,G)=\tau^{1+jm}\exp\left(j\sum_A q_A\right)B_j .
\end{equation}
After taking logarithms these identities give a rational linear change from the density coordinates to $(d,q,\log B_1,\log B_2)$. We first identify the possible $q$ on the face $U+V=0$, then determine the range of $d$ for each $q$.

\subsection{Marginal deficits and private information}

For a quasi-uniform table on alphabets of sizes $n_i$, the logarithmic deficit of the support of a projection decomposes as
\[
 \log\frac{\prod_{i\in A}n_i}{|S_A|}
 =\sum_{i\in A}\log\frac{n_i}{|S_i|}
   +\left(\sum_{i\in A}\log|S_i|-\log|S_A|\right).
\]
The first term accounts for unused letters; the second measures dependence among the columns. Write $C(h)_A=\sum_{i\in A}h_i-h_A$ and define
\begin{equation}\label{eq:dep}
 \DD_p=\left\{x:x_A=\sum_{i\in A}b_i+C(h)_A,\quad
              b_i\ge0,\ h\in\Gamma_p\right\}.
\end{equation}

\begin{lemma}\label{lem:iso}
The cone $\DD_p$ is closed and rationally linearly isomorphic to $\Gamma_p$.
\end{lemma}
\begin{proof}
Write $\mi i=\N\setminus\{i\}$. For $y\in\Gamma_p$ put $\beta_i=y_{\N}-y_{\mi i}\ge0$. On entropy vectors this is $\HH(X_i\mid X_{\mi i})$. We use $\HH(X\mid Y)=\HH(X,Y)-\HH(Y)$, the mean entropy of the conditional law of $X$ given $Y$. The tight--modular decomposition of Mat\'u\v{s} and Csirmaz \cite[Theorem~1 and Corollary~2]{MC} asserts that
\[
 h_A=y_A-\sum_{i\in A}\beta_i
 \quad\text{defines a vector }h\in\Gamma_p
 \quad\text{with }h_{\N}=h_{\mi i}\ \text{for all }i.
\]
Such a vector is called \emph{tight}. Conversely, adding any nonnegative modular vector $(\sum_{i\in A}\beta_i)_A$ preserves membership in $\Gamma_p$.

The map $C$ annihilates modular vectors. We may therefore take $h$ tight in \eqref{eq:dep}. Map $y$ to $x$ by taking its tight part $h$ and $b_i=\beta_i$ in that formula. To invert the map, put $v_A=x_A-\sum_{i\in A}x_i=C(h)_A$ and $v_\varnothing=0$. Tightness gives $v_{\N}-v_{\mi i}=h_i$, so
\begin{equation}\label{eq:inverse}
 b_i=x_i,\qquad h_i=v_{\N}-v_{\mi i},\qquad
 h_A=\sum_{i\in A}h_i-v_A,\qquad y_A=h_A+\sum_{i\in A} b_i .
\end{equation}
This gives mutually inverse rational linear maps. Closedness follows by applying the inverse to a convergent sequence in $\DD_p$ and using closedness of $\Gamma_p$.
\end{proof}

For any law on alphabets of sizes $n_i$, put $q_A=\sum_{i\in A}\log n_i-a_A$. Taking $h$ from \eqref{eq:box} and $b_i=\log n_i-h_i\ge0$ gives $x\in\DD_p$ with
\begin{equation}\label{eq:qbox}
             q_A-U\le x_A=\sum_{i\in A}\log n_i-h_A\le q_A+V .
\end{equation}
For the root groups $n_i=n^k$. Dividing \eqref{eq:qbox} by the profile scale and passing to limits shows that $q\in\DD_p$ on $U+V=0$, without requiring a bound on the scaled logarithm of $n$.

\subsection{The cost of normalization}\label{sec:offset}

Write $v=v(H)$ and set
\[
 \theta(q)=\sum_{i=1}^p(q_{\N}-q_{\mi i}),\qquad \ell=d-\theta(q).
\]
By \eqref{eq:q},
\[
 \theta(q)=pk\log n-\sum_i(a_{\N}-a_{\mi i}).
\]
For $q\in\DD_p$ represented by a tight $h$ in \eqref{eq:dep}, we have $\theta(q)=\sum_i(b_i+h_i)$ by \eqref{eq:inverse}. In the table construction of Section~\ref{sec:attain}, matching the letter in column $i$ has logarithmic cost $h_i+b_i$ after rescaling and taking the limit. The next lemma shows that no host can achieve a smaller total cost on $U+V=0$. The error bound away from this face will allow us to expose the equality case in the ambient cone.

\begin{lemma}\label{lem:slack}
On the entire density cone,
\begin{equation}\label{eq:slack}
                 \ell+pU+\tfrac{3p}{2}V\ \ge\ 0 .
\end{equation}
\end{lemma}
\begin{proof}
In a uniform homomorphism let $X$ be the root images and $Y$ the remaining images. Given $Y$, the choices for the roots form a Cartesian product, since the roots are independent in $H$. The groups $X_i$ are therefore conditionally independent given $Y$. Conditioning further on the event $E$ of Lemma~\ref{lem:event} may destroy this independence. We bound the resulting dependence by the cost of conditioning.

Write $P$ for the law of $(X,Y)$, $P'=P(\,\cdot\mid E)$ and $\pi=P(E)$. Denote by $\KL(R\Vert S)=\sum_{u:R(u)>0}R(u)\log(R(u)/S(u))$ the relative entropy for $R$ supported on $\supp S$. Since $P_{X\mid Y}=\prod_iP_{X_i\mid Y}$, inserting $\prod_i P'_{X_i\mid Y}$ into the conditional likelihood ratio gives
\begin{align*}
 -\log\pi
 &=\KL(P'\Vert P)\\
 &=\KL(P'_Y\Vert P_Y)
    +\sum_i\EE_{P'_Y}\KL(P'_{X_i\mid Y}\Vert P_{X_i\mid Y})
    +T',\\
 T'&=\sum_i\HH'(X_i\mid Y)-\HH'(X\mid Y).
\end{align*}
Indeed, $T'$ is the mean relative entropy of $P'_{X\mid Y}$ with respect to the product of its marginals. Nonnegativity of relative entropy yields $T'\le-\log\pi$. By the chain rule and conditional subadditivity,
\[
 \HH'(X\mid Y)-\HH'(X_i\mid X_{\mi i},Y)
 =\HH'(X_{\mi i}\mid Y)\le\sum_{j\ne i}\HH'(X_j\mid Y).
\]
Summing over $i$ and subtracting $(p-1)\HH'(X\mid Y)$ gives
\[
 \HH'(X\mid Y)-\sum_i\HH'(X_i\mid X_{\mi i},Y)\le (p-1)T'.
\]
The conditioned law is uniform on $M\pi$ maps. Using $\HH'(Y)\le(v-kp)\log n$ and dropping $Y$ from the conditioning of each summand, we obtain
\begin{align*}
 \log M+\log\pi&=\HH'(Y)+\HH'(X\mid Y)\\
 &\le(v-kp)\log n+\sum_i\big(\HH'(X)-\HH'(X_{\mi i})\big)
                -(p-1)\log\pi .
\end{align*}
Apply the upper bound of \eqref{eq:event} to $X$ and the lower bound to each $X_{\mi i}$, with $a_\varnothing=0$ for the empty tuple. Since $-\log\pi\le\Delta+\log8$,
\[
 \log M\le (v-kp)\log n+\sum_i(a_{\N}-a_{\mi i})
                +p(U+V+\Delta)+O_p(1).
\]
Subtracting from $v\log n$ gives $d\ge\theta(q)-p(U+V+\Delta)-O_p(1)$. Applying this inequality to tensor powers of $G$ removes the additive constant by homogeneity. Since $\Delta=V/2$, \eqref{eq:slack} follows on generators and hence on the cone.
\end{proof}

\subsection{Realization and the two supporting equalities}\label{sec:attain}

Fix $x\in\DD_p$ and take $b,h$ as in \eqref{eq:inverse}. Apply Lemma~\ref{lem:type} to $h$ and enlarge alphabet $i$ to size $n_i=\lceil |S_i|e^{Lb_i}\rceil$ without adding rows. In the host of Section~\ref{sec:table} give every class the same size, a multiple of $|S_{\N}|$ and of all $n_i$. Repeat each row equally often in $C_z$ and each letter, including unused ones, equally often in $C_{r_i}$. All other classes consist of copies of their original vertices. Adjacency is defined by the same matching rule as before.

Every homomorphism still respects the classes. A uniform random map respects them with probability $v^{-v}$ and then satisfies the letter constraints for any given row with probability $\prod_i n_i^{-1}$. Conditional on success the row is uniform. The images of $R_A$ are uniform on a fraction
\[
     v^{-k|A|}\frac{|S_A|}{\prod_{i\in A}n_i}
\]
of all tuples: the classes must be correct and the letters must form a projected row, while all choices within each letter and at the other roots are free. Consequently
\begin{equation}\label{eq:table}
 \tau=v^{-v}\prod_i n_i^{-1},\qquad
 Q_A=v^{k|A|}\frac{\prod_{i\in A}n_i}{|S_A|},\qquad B_1=B_2=1 .
\end{equation}
Thus $q/L\to x$ and $d/L\to\sum_i(h_i+b_i)=\theta(x)$.

To vary $d$ alone, represent the host by its equal-step graphon and multiply the graphon by $r=\exp(-Ls/e(H))$ for a prescribed $s\ge0$. This multiplies each density by $r^{e(F)}$. As the copies of $H$ are edge-disjoint, $e(D_A)=2e(H)$ and $e(T_j)=(1+jm)e(H)$. Hence $Q_A$ and $B_j$ are unchanged, while $d$ increases by $Ls$.

For each fixed $L$ we can approximate these densities simultaneously by finite simple graphs. Indeed, sample $N$ independent uniform points and then draw edges independently with the graphon probabilities. For a fixed source, noninjective maps contribute $O(1/N)$ to the error in expectation; pairs of maps with overlapping images contribute $O(1/N)$ to the variance, and disjoint pairs are independent. Since all target densities are positive, we may choose $N$ for each $L$ so that every log density is approximated within $1$ before division by $L$.

By \eqref{eq:qbox}, Lemma~\ref{lem:slack} and the construction above, the face $U+V=0$ is precisely
\begin{equation}\label{eq:product}
 (d,q,\log B_1,\log B_2)=(\theta(x)+s,x,0,0),\qquad
       x\in\DD_p,\quad s\ge0 .
\end{equation}
The inverse recovers $x=q$ and $s=\ell$, giving the claimed rational linear isomorphism with $\Gamma_p\times\RR_{\ge0}$.

\Needspace{6\baselineskip}
The supporting functional
\[
                    (U+V)+\big(\ell+pU+\tfrac{3p}{2}V\big)
\]
is a sum of two nonnegative forms on the ambient cone. The first vanishes precisely on \eqref{eq:product}, where the second equals $s$. Thus $s=0$ defines an exposed face of the original density cone, completing the proof of Theorem~\ref{thm:faces}.

\section{Geometric consequences}\label{sec:geometry}

\begin{proof}[Proof of Corollary~\ref{cor:geometry}]
Take $p=4$ in Theorem~\ref{thm:faces} and let $C$ be either graph cone. There is a supporting functional $L$ and a linear map $T$ on $E=\operatorname{span}\Gamma_4$, injective on $E$, such that
\[
       C\cap\ker L=T\Gamma_4,\qquad
       \Gamma_4=\{h\in E:Th\in C,\ L(Th)=0\}.
\]
Any finite system of linear inequalities defining $C$ would therefore give one for $\Gamma_4$, contrary to Mat\'u\v{s}'s theorem \cite{Matus} (see also \cite[\S3, Implication~2]{CG}).

For the stronger assertion we invoke Takahashi \cite{Takahashi}: the closure of the entropy vectors of four finite random variables is not semialgebraic over the reals. This closure is $\Gamma_4$. The common alphabet in the cited formulation can be obtained by adjoining unused symbols; changing the logarithm base rescales the cone by a positive constant. A semialgebraic description of $C$ would give one for $\Gamma_4$ by the same linear substitution.

By the Tarski--Seidenberg theorem \cite[Theorem~2.3]{Coste}, even a description using finitely many auxiliary real variables and polynomial tests would make $C$ semialgebraic. This includes every finite-dimensional semidefinite lift
\[
 C=\big\{x:\exists z\in\RR^r,\quad
 A_0+\textstyle\sum_i x_i A_i+\sum_j z_j B_j\succeq0\big\}
\]
since positive semidefiniteness of a real symmetric matrix is equivalent to nonnegativity of all principal minors.
\end{proof}

\subsection{A polynomial preimage with a flat boundary}\label{sec:flat}

A polynomial substitution in either face gives the same planar set, with an upper boundary approaching zero faster than any power along a sequence. Following Takahashi \cite{Takahashi}, put $\delta=xy/4$ and define $h=\Phi(x,y)\in\RR^{15}$ by
\[
\begin{aligned}
 h_1=h_2&=3, &h_3=h_4&=3/2,\\
 h_{12}&=5+3\delta+y, &h_{34}&=3-\delta,\\
 h_{13}=h_{14}=h_{23}=h_{24}&=4, & h_{134}=h_{234}&=5-\delta,\\
 h_{123}=h_{124}=h_{1234}&=6+2\delta+y.
\end{aligned}
\]
Put $S=\Phi^{-1}(\Gamma_4)$ and $x_n=2^{-n-3}$ for integers $n\ge0$. Takahashi's estimates \cite{Takahashi} show that the vertical section at $x_n$ contains a positive ordinate and that every such ordinate is at most $2^{-2^n}$. Since $S$ is closed, that section has a maximum $y_n$. Thus for every integer $m\ge0$,
\[
                         0<y_n/x_n^m\le 2^{-2^n+m(n+3)}\longrightarrow 0.
\]
If $S$ were semialgebraic, its boundary would be contained in the union of the zero sets of finitely many nonzero polynomials from a sign description. One of them would vanish at infinitely many of the boundary points $(x_n,y_n)$. After dividing out the largest power of $y$, write it as $a(x)+yb(x,y)$ with $a\ne0$. For some integer $m\ge0$, $|a(x)|$ is bounded below by a positive multiple of $x^m$ as $x\downarrow0$. This contradicts $y_n=o(x_n^m)$ and boundedness of $b$ near the origin. The same set $S$ is obtained from either graph cone by imposing $\Phi(x,y)\in E$ and $T\Phi(x,y)\in C\cap\ker L$.

\subsection{Valid exponents}\label{sec:exp}

For fixed $\F$ as above, membership of $\lambda\in\RR^{\F}$ in $C^*=\{\lambda:\lambda\cdot x\ge0\text{ for every }x\in C\}$ means, for counts and densities respectively,
\[
 \prod_{F\in\F}\hm(F,G)^{\lambda_F}\ge1
 \quad\text{or}\quad
 \prod_{F\in\F}t(F,G)^{\lambda_F}\le1
\]
for all finite hosts admitting every graph in the list. The complement of $C^*$ is the projection of $\{(\lambda,x):x\in C,\ \lambda\cdot x<0\}$. Thus duality preserves semialgebraicity in both directions for closed convex cones, by Tarski--Seidenberg and the bipolar theorem. Neither set of valid real exponents is semialgebraic.

\section{From information inequalities to density comparisons}\label{sec:pair}

Theorem~\ref{thm:pair} requires a comparison on all hosts, including those with zero counts. We first use the uniform error bounds \eqref{eq:qbox} to remove the supporting equality, and then enforce connectivity without changing the validity of the comparison.

\subsection{An inequality for arbitrary laws}

Write $c\cdot y\ge0$ on $\Gamma_p$ as $\gamma\cdot x\le0$ on $\DD_p$ by substituting \eqref{eq:inverse} in $-c\cdot y=\gamma\cdot x$. The new coefficients are rational. Put
\[
  a=\sum_{\gamma_A>0}\gamma_A,\qquad b=\sum_{\gamma_A<0}(-\gamma_A).
\]
\begin{lemma}\label{lem:uncond}
The inequality $\gamma\cdot x\le0$ holds on $\DD_p$ if and only if, for all positive integers $n_1,\ldots,n_p$ and all joint laws on alphabets of these sizes,
\begin{equation}\label{eq:global}
                    \gamma\cdot q\ \le\ aU+bV .
\end{equation}
Here $q_A=\log(s_A\prod_{i\in A}n_i)$ uses the full alphabet sizes, including unused letters; the law need not be uniform.
\end{lemma}
\begin{proof}
For positive coefficients use $q_A\le x_A+U$ in \eqref{eq:qbox}; for negative coefficients use $q_A\ge x_A-V$. This proves necessity. If $\gamma\cdot x>0$ at a point of $\DD_p$, take the padded tables of Section~\ref{sec:density} \emph{before} encoding them by graphs. Then $q/L\to x$ and $U=V=0$ exactly. Some finite table violates \eqref{eq:global} strictly.
\end{proof}

\subsection{Products of marginal moments}

Let $K\ge0$ be a function on the product of $p$ finite sets of sizes $n_i$, equipped with the uniform product measure. Put $\tau=\EE K$ and $K_A(x_A)=\EE_{x_{\N\setminus A}}K(x)$. The quantities that arise on gluing copies of a graph at the roots are
\[
 \tau,\qquad D_A(K)=\EE K_A(x_A)^2,\qquad
 T_j(K)=\EE_x K(x)\prod_A K_A(x_A)^j .
\]
For $\tau>0$, let $X$ have density $K/\tau$ with respect to the uniform measure. Writing $n_A=\prod_{i\in A}n_i$, we have
\[
 P_A(u)=\frac{K_A(u)}{n_A\tau},\qquad
 Q_A=n_A\sum_u P_A(u)^2=\frac{\EE K_A^2}{\tau^2},\qquad
 Z_A=\frac{K_A(X_A)}{\tau Q_A}.
\]
In the expectation defining $B_j$ only the central copy is sampled from this law; $K_A$ already averages the other coordinates. Thus
\[
 B_j=\EE_x\left[\frac{K(x)}{\tau}\prod_A
               \left(\frac{K_A(x_A)}{\tau Q_A}\right)^j\right]
     =\frac{T_j(K)}{\tau^{1+jm}(\prod_A Q_A)^j}.
\]
Substitute $q_A=\log Q_A$ and \eqref{eq:penalty} in \eqref{eq:global}. Since $Q_A=D_A(K)/\tau^2$, clearing the rational coefficients with a positive common denominator $D$ and exponentiating gives monomials $P_\pm(K)$ in $\tau,D_A(K),T_j(K)$ with nonnegative integer exponents such that
\begin{equation}\label{eq:ratio}
        \log\frac{P_+(K)}{P_-(K)}=D\big(aU+bV-\gamma\cdot q\big).
\end{equation}
The monomials have the same degree in $K$: the right side is invariant under multiplication of $K$ by a positive scalar, and the individual factors have degrees $1,2,1+jm$, respectively. An empty product is interpreted as $1$.

\subsection{A common vertex cut}\label{sec:anchors}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
By Appendix~\ref{sec:appendix} choose a $k$-connected graph $J$ whose only endomorphism is the identity, in which $p$ single roots $r_i$ and $k$ further vertices $a_1,\ldots,a_k$, called anchors, together form an independent set. Require a vertex $z$ outside this set adjacent to all roots. Fix $J$ once for each $p,k$.

For each sign form $F_\pm$ from the factors of $\tau^2P_\pm(K)$. Use one copy of $J$ for each factor $\tau$, and construct the factors $D_A(K),T_j(K)$ from $J$ as in Section~\ref{sec:graphs}, using $R_i=\{r_i\}$. Keep the roots of distinct factors separate. Identify corresponding anchors in \emph{all} copies, including the two supplied by $\tau^2$.

The copies are edge-disjoint and the common degree in $K$ counts them, so the two graphs have the same positive number of edges. Deleting fewer than $k$ vertices leaves every copy connected and at least one common anchor. Deleting all anchors separates the two extra copies and leaves each component inside a single factor, of order at most $(1+2m)v(J)$. Mapping every copy identically onto one fixed copy gives a retraction onto the core $J$.

Fix a host $G$ of order $n>0$. For $y\in V(G)^k$ and $x\in V(G)^p$ let $K_y(x)$ be the probability that a random map $J\to G$ is a homomorphism, given that its anchors go to $y$ and its roots to $x$. The remaining images are independent uniform vertices. Put $\tau_y=\EE_x K_y(x)$.
Conditional on the anchor images, distinct factors use disjoint sets of random choices. Within each factor the copies are independent once the shared root images are fixed. Averaging over the remaining images, then the roots and finally the anchors yields
\begin{equation}\label{eq:anchors}
              t(F_\pm,G)=\frac{1}{n^k}\sum_{y\in V(G)^k}\tau_y^2 P_\pm(K_y).
\end{equation}
If the information inequality is valid, Lemma~\ref{lem:uncond} and \eqref{eq:ratio} compare the summands for each $y$ with $\tau_y>0$. For $\tau_y=0$ both summands vanish. For the empty host both densities are zero by convention. This proves the comparison on finite hosts and hence on graphons by the sampling argument of Section~\ref{sec:attain}. The converse implication from graphons to finite hosts follows by taking step graphons.

Suppose instead that $\gamma\cdot x^\ast>0$ for some $x^\ast\in\DD_p$. Use the padded tables for $x^\ast$ from Section~\ref{sec:attain} and construct the equal-class host with $J$ in place of $H$. The anchors carry no labels, and every pair of classes corresponding to an edge incident with an anchor is joined completely. The class projection forces every homomorphism to respect the classes. Thus $K_y=0$ for incorrect anchor classes and all correct assignments give the same nonzero $K_y$.

Put $v'=v(J)$. Each root image ranges over all $n$ host vertices, whereas $n_i$ now denotes the padded alphabet size in column $i$. Under the law with density $K_y/\tau_y$ for a correct assignment, the projection onto $A$ is uniform on a fraction $(v')^{-|A|}|S_A|/\prod_{i\in A}n_i$ of the $n^{|A|}$ tuples, by the class and letter constraints in \eqref{eq:table}. Hence
\[
 q_A=|A|\log v'+\sum_{i\in A}\log n_i-\log|S_A|,\qquad U=V=0 .
\]
It follows that $q/L\to x^\ast$. For sufficiently large $L$, $\gamma\cdot q>0$, so every nonzero summand in \eqref{eq:anchors} gives a strict reverse comparison by \eqref{eq:ratio}. At least one such summand occurs, yielding a finite counterexample.
\end{proof}

\subsection{Finite tests}

\begin{proof}[Proof of Corollary~\ref{cor:finite}]
Fix $k,N$ and use the same $J$ for all inputs with $p=4$. The cone
\[
 C=\{\gamma:\gamma\cdot x\le0\text{ for all }x\in\DD_4\}
\]
contains the negative orthant by subadditivity, so it is full dimensional. It is nonpolyhedral by polarity, Lemma~\ref{lem:iso} and Mat\'u\v{s}'s theorem. Some closed orthant $O$ has $C\cap O$ full dimensional and nonpolyhedral. Indeed, the full-dimensional pieces cover $C$ by approximation from the interior off the coordinate hyperplanes. If all were polyhedral, their finite generating sets together would generate $C$.

On $O$ the quantities $a,b$ are linear in $\gamma$. Impose \eqref{eq:global} on the laws induced by every nonzero $K_y$ for hosts of order at most $N$. There are only finitely many such laws, since $K_y$ depends on $J,G,y$ alone. The resulting polyhedral cone $P\subseteq O$ contains $C\cap O$ by Lemma~\ref{lem:uncond}, and the containment is strict.

Move a point of $P\setminus C$ slightly toward an interior point of $C\cap O$. The new point is interior to $P$ and still outside the closed set $C$. Hence we may choose a rational $\gamma$ there, even though the constraints can have irrational coefficients. Expressing $x$ in terms of $y$ by the rational isomorphism of Lemma~\ref{lem:iso}, we read off rational coefficients $c$ from $-\gamma\cdot x$. The resulting pair passes every small test by \eqref{eq:anchors}, yet fails on a finite host by Theorem~\ref{thm:pair}. Multiplicativity of densities gives the claim for tensor products.
\end{proof}

\appendix
\section{Rigid templates with prescribed vertices}\label{sec:appendix}

For completeness we give the counting argument that supplies $H$ and $J$; see also K\"otters \cite{Kotters}. For fixed $k$, a random graph $G(n,1/2)$ is $k$-connected and has no endomorphism other than the identity with probability $1-o(1)$. This suffices, since the requirements on the roots, anchors and their incidences with $z$ prescribe finitely many edge indicators and hence have probability bounded away from zero.

Every noninjective endomorphism has a power that retracts the graph onto a proper subset: take a sufficiently large multiple of the order of the permutation on the stable image. Fix a retraction as a set map onto $s=n-r$ vertices, $r\ge1$. There are at most $n^{2r}$ choices, by specifying the discarded vertices and their images. Write $b_1,\ldots,b_s$ for the fibre sizes and let $t$ of them exceed one.

All edges within a fibre must be absent. Between fibres $i,j$, either the two retained vertices are adjacent or all $b_i b_j$ possible edges must be absent. The probability of this event is $1/2+2^{-b_i b_j}$, at most $3/4$ if either fibre is nonsingleton. At least $t(s-1)/2$ pairs meet this condition. These tests use disjoint edge indicators, so the probability that the map is a homomorphism is at most
\[
 2^{-\sum_i\binom{b_i}{2}}(3/4)^{t(s-1)/2},\qquad
 \sum_i\binom{b_i}{2}\ge\tfrac12\sum_i(b_i-1)^2\ge \frac{r^2}{2t}.
\]
For $s\ge\sqrt n$, the arithmetic--geometric mean inequality gives the bound $\exp(-c r\sqrt{s-1})$ for an absolute $c>0$. Even after multiplying by $n^{2r}$, the sum over $r$ tends to zero. For $s<\sqrt n$ the first factor alone is at most $\exp(-c' n^{3/2})$, since $t\le s$ and $r=n-s$; there are at most $n^n$ maps in total.

A permutation moving $r\ge2$ vertices moves at least $r(n-r)+\binom r2-r/2\ge r(n/2-1)$ unordered pairs. On an orbit of length $l\ge2$ all edge indicators must agree, an event of probability $2^{1-l}\le 2^{-l/2}$. Summing the resulting bound $2^{-r(n/2-1)/2}$ over at most $n^r$ permutations for each $r$ gives $o(1)$.

After deleting a specified set of fewer than $k$ vertices, let $m'$ vertices remain. Disconnection has probability at most
\[
 \sum_{1\le i\le m'/2}\binom{m'}i 2^{-i(m'-i)}
 \ \le\ \sum_{i\ge1}(m'2^{-m'/2})^i.
\]
This is exponentially small, and there are only $O_k(n^{k-1})$ deletion sets. Thus the templates exist. To find them, enumerate finite graphs in increasing order, checking the specified pairs, the vertex cuts and all maps to the graph itself. No efficiency bound is needed.

\Needspace{13\baselineskip}
\section*{Statement of AI use.}
Under the authors' guidance, ChatGPT (GPT-6.2 Astra and GPT-6.3 Astra)
developed the constructions and results presented here, wrote this preprint
and assisted with the Lean formalization. The authors are preparing a new version with an improved presentation
to replace it.

\smallskip
\noindent\textbf{Formal verification.}\enspace
Theorems~\ref{thm:faces} and~\ref{thm:pair}, the nonpolyhedrality assertion
of Corollary~\ref{cor:geometry} and Corollary~\ref{cor:finite} have been
formalized in Lean~4.30.0 with Mathlib~v4.30.0 without unproved mathematical
premises. For nonsemialgebraicity, the obstructions to polynomial descriptions
with auxiliary variables and to semidefinite lifts, and the result on valid
exponents in Section~\ref{sec:exp}, the sole additional hypothesis is
Takahashi's theorem on $\Gamma_4$ \cite{Takahashi}. The external Lean proof,
developed with OpenAI Codex, was checked separately at the linked revision
and the definitions were verified to agree. The certificate does not include
that proof or a separate formalization of the estimates illustrating it
in Section~\ref{sec:flat}.
Some formal arguments differ from those given here; for instance, the
semidefinite obstruction uses a Gram factorization.

\smallskip
\noindent Lean certificate for this version:
{\urlstyle{same}\url{https://github.com/Yazum/entropy-cones-graph-profiles}}.


\clearpage
\begin{thebibliography}{99}
\small\raggedright
\bibitem{BRST} G. Blekherman, A. Raymond, M. Singh and R. R. Thomas, Tropicalization of graph profiles, \emph{Trans. Amer. Math. Soc.} \textbf{375} (2022), 6281--6310. \href{https://arxiv.org/abs/2004.05207}{arXiv:2004.05207}.
\bibitem{BR} G. Blekherman and A. Raymond, A path forward: Tropicalization in extremal combinatorics, \emph{Adv. Math.} \textbf{407} (2022), 108561. \href{https://arxiv.org/abs/2108.06377}{arXiv:2108.06377}.
\bibitem{MC} F. Mat\'u\v{s} and L. Csirmaz, Entropy region and convolution, \href{https://arxiv.org/abs/1310.5957}{arXiv:1310.5957} (2013).
\bibitem{Matus} F. Mat\'u\v{s}, Infinitely many information inequalities, \emph{2007 IEEE International Symposium on Information Theory}, 41--44 (2007).
\bibitem{CG} T. Chan and A. Grant, Non-linear information inequalities, \emph{Entropy} \textbf{10} (2008), 765--775. \href{https://www.mdpi.com/1099-4300/10/4/765}{doi:10.3390/e10040765}.
\bibitem{Takahashi} Y. Takahashi, \href{https://github.com/lefttosolve2/open-math-agents/blob/cf71e1a42eeb86ea579bf51c75cf4d0f4ec81736/proofs/itp-entropy-region.lean}{\emph{Disproof of semialgebraicity of the four-variable almost-entropic cone}}, computer-verified proof in Lean~4, Left to Solve (2026).
\bibitem{KR} S. Kopparty and B. Rossman, The homomorphism domination exponent, \emph{European J. Combin.} \textbf{32} (2011), 1097--1114.
\bibitem{Szegedy} B. Szegedy, Sparse graph limits, entropy maximization and transitive graphs, \href{https://arxiv.org/abs/1504.00858}{arXiv:1504.00858} (2015).
\bibitem{AK} M. Abo Khamis, P. G. Kolaitis, H. Q. Ngo and D. Suciu, Bag query containment and information theory, \emph{ACM Trans. Database Syst.} \textbf{46} (2021), Article 12. \href{https://arxiv.org/abs/1906.09727}{arXiv:1906.09727}.
\bibitem{Noel} J. A. Noel, Nonpolyhedrality and undecidability for tropical homomorphism density profiles, \href{https://hexagonmath.org/2612.01868v1}{Hexagon:2612.01868v1} (2026).
\bibitem{Chen} R. Chen, Undecidability of bag query containment and unconditional linear information inequalities, \href{https://github.com/Crykkkk/math/releases/tag/bag-containment-v1.4}{preprint} (2026).
\bibitem{Kotters} J. K\"otters, Almost all graphs are rigid---revisited, \emph{Discrete Math.} \textbf{309} (2009), 5420--5424.
\bibitem{Coste} M. Coste, \href{https://perso.univ-rennes1.fr/michel.coste/polyens/SAG.pdf}{\emph{An introduction to semialgebraic geometry}}, lecture notes, Institut de Recherche Math\'ematique de Rennes (2002).
\end{thebibliography}
\end{document}